\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Unbounded Generation Length}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={The Sharp Lower Bound for Unbounded Generation Length},
  pdfsubject={Dimension costs and sharp lower growth in multilinear identity classes},
  pdfkeywords={Algebra length, multilinear identities, Specht modules, matrix rank, generation}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\codim}{codim}
\newcommand{\V}{\mathcal V}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{The Sharp Lower Bound for\\ Unbounded Generation Length}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Fix multilinear identities for a finite set of multilinear operations
of arity at least two. The length of a generating subspace is the
least bound on the number of inputs per word needed to span the
algebra. Let \(\Lambda(N)\) be the maximum of this length in
dimension at most \(N\). If \(\Lambda\) is unbounded, then for all
sufficiently large \(N\)
\[
                 \Lambda(N)\ge
                    \left\lceil 4\,\frac{\log N}{\log\log N}\right\rceil .
\]
The threshold depends only on the operation symbols and their arities.
The proof realizes each degree \(d\) admitting a nonzero word as an
exact length in dimension at most \(C^d d^{d/4}\). The key is one
linear functional whose partial permutation orbits are small at
all cuts. A fixed list of identities for one binary product attains
the asymptotic constant four over every field of characteristic zero.
For each positive characteristic we construct a one-product example
of the same order, with upper asymptotic coefficient at most \(32\).
The bounds also hold when \(N\) limits the codimension of the
generating subspace.
\end{abstract}
\noindent\textbf{Keywords:} Length of algebras, multilinear identities,
Specht modules, context matrices, minimum rank.

\noindent\textbf{2020 Mathematics Subject Classification:} 17A01, 17A30, 20C30, 15A03.

\section{Introduction}

In an algebra with one unrestricted binary product, the rules
\(e_i e_i=e_{i+1}\) for \(0\le i<n\), with all other basis products
zero, give length \(2^n\) from the line spanned by \(e_0\).
Associativity changes the picture. Words of length at most \(n\)
suffice in dimension \(n\), since the span grows at every step until
it is full. The ideal generated by \(x\) in \(K[x]/(x^{n+1})\)
attains this linear bound. Identities forcing every sufficiently
long word to vanish give a bounded length function.

How close can one come to bounded length while still admitting
arbitrarily long generation? The identities must stay fixed as the
dimension grows. In particular, a separate choice of identities
at each dimension would not suffice.

\subsection{The two dimension bounds}
Fix a field \(K\) and a finite signature \(\Omega\) of multilinear
operations of arities from \(2\) to \(r\), with \(r\) the maximum
arity (take \(r=2\) for the empty signature). Words are ordered
rooted trees with the prescribed operations at their internal
vertices. The degree counts leaves, including repeated inputs.
There are no constants and no unit supplied at degree zero.
An identity of degree \(d\ge2\) is a linear combination of words
using \(x_1,\ldots,x_d\) exactly once each in every term, set equal
to zero. An identity class \(\V\) consists of the finite-dimensional
algebras satisfying a fixed, possibly infinite, list of such identities.

For a nonzero algebra \(A\) generated by a subspace \(S\), let
\(L(A,S)\) be the least \(d\) for which words of degree at most \(d\)
on \(S\) span \(A\). The \emph{excess} is \(b(A,S)=\dim A-\dim S\).
Over all such pairs in \(\V\), set
\[
 \Lambda_\V(N)=\max_{\dim A\le N}L(A,S),\qquad
 M_\V(B)=\max_{b(A,S)\le B}L(A,S).
\]
Here \(N\ge1\) and \(B\ge0\) are integers. Both maxima exist, as
recalled in Section~\ref{sec:univ}. Their unboundedness is
equivalent, since both ranges exhaust the same pairs. We then
call \(\V\) unbounded. The total dimension constraint is stronger
because \(b(A,S)<\dim A\). Logarithms are to base two unless
another base is indicated. For large
\(X\) write
\[
              \psi(X)=\frac{\log X}{\log\log X}.
\]

\subsection{Main results}
\begin{theorem}[Uniform lower bound]\label{thm:lower}
There is a threshold depending only on \(\Omega\) such that for
every field, every unbounded class in that signature and every
integer \(X\) above the threshold,
\begin{equation}\label{eq:floor}
        M_\V(X)\ \ge\ \Lambda_\V(X)\ \ge\ \lceil 4\psi(X)\rceil .
\end{equation}
More precisely, if a word of degree \(d\ge2\) is not identically
zero in an identity class \(\V\), even a bounded one, some pair
in \(\V\) has length exactly \(d\) and
\[
          \dim S\le d,\qquad \dim A\le C_\Omega^d d^{d/4}.
\]
\end{theorem}

The assertion concerns the degree. The construction need not
preserve the particular word that witnesses nonvanishing.

\begin{theorem}[Examples with a single binary product]\label{thm:sharp}
The following classes have models of every exact positive length.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item A single list of integral multilinear identities defines, over
every field of characteristic zero, a class \(\LL\) with
\[
       \Lambda_\LL(X)\sim M_\LL(X)\sim4\psi(X).
\]
If \(D_\LL(d)\) and \(B_\LL(d)\) denote the minima of \(\dim A\)
and \(b(A,S)\), respectively, among pairs of length exactly \(d\),
then as \(d\to\infty\),
\[
 \log D_\LL(d)=\tfrac14 d\log d+O(d),\qquad
 \log B_\LL(d)=\tfrac14 d\log d+O(d).
\]
\item For each prime \(p\) there is a list over \(\F_p\) defining,
over every field of characteristic \(p\), a class \(\HH_p\) with
\[
   4\ \le\ \liminf_{X\to\infty}\frac{\Lambda_{\HH_p}(X)}{\psi(X)}
   \ \le\ \limsup_{X\to\infty}\frac{M_{\HH_p}(X)}{\psi(X)}
   \ \le\ 32 .
\]
\end{enumerate}
For each example the defining list can be computed through any
prescribed degree.
\end{theorem}

Thus four is the largest universal coefficient and is optimal in
characteristic zero. The constant \(32\) is an upper estimate for
the construction in positive characteristic. We do not determine the
best coefficient at a fixed prime or assert that the examples have
finite bases of identities. Computability here means that an
algorithm outputs the defining identities up to a given degree.
It gives no practical bound on the running time.

Both growth conclusions concern
the full sequence of budgets and carry over to every unbounded
identity subclass of the respective example by monotonicity and
Theorem~\ref{thm:lower}.

\subsection{Why the coefficient is four}
The decisive quantity is the cost of retaining a nonzero word of
degree \(d\). One functional on the top degree gives a quotient
whose homogeneous dimensions are ranks of context matrices.
For any split of the input names there is a smaller side of size
at most \(d/2\). We choose the functional so that permuting any
\(b\) names moves it in a space of dimension at most
\(2^d(\sqrt{2d})^b\). A single choice works at every cut.
At the middle cut this costs \(d^{d/4}\) up to exponential factors.

For the reverse direction we prescribe identities that force every
nonzero long word to give a matrix of large rank at an internal cut.
The challenge is keeping a nonzero word when the conditions overlap.
In characteristic zero we bound the dimension lost when one more
input is appended. In positive characteristic we arrange that the
spaces used for smaller intervals embed, with large multiplicity,
in the space for a larger interval.

\subsection{Related work}
Guterman and Kudryavtsev developed the characteristic-sequence
method for the length of nonassociative algebras \cite{GK20}.
Their notion of slowly growing length gives a linear upper bound
in the dimension \cite{GK22}. They also studied which lengths
occur for unital algebras of a given dimension \cite{GK24}.
Our question has a different order of quantifiers. We fix the
identities, maximize length over the class at each dimension
budget, and ask for a lower bound common to all unbounded classes.

The rank of a tree series is classically studied through the matrix
of trees against one-hole contexts \cite{BL,KMW}. Related Hankel
matrices give circuit lower bounds \cite{FLOS}. Minimization over
a single functional for exact length is treated in \cite{Li}.
We include the arguments we need. The additional estimate here
controls all partial permutation orbits of the chosen functional,
including in modular characteristic.

Giambruno and Zaicev \cite{GZ} use words to study growth of
multilinear codimensions, which count independent operations of
a fixed degree modulo identities. Mishchenko and Valenti \cite{MV}
encode binary words by left and right multiplications and use
forbidden factors to control the surviving products. We use the
period-doubling sequence \cite{Spitalsky} to locate intervals where
additional permutation identities force high rank. Our parameter
is the model dimension needed to realize an exact length.

The matrix spaces below use the diagonal method
\cite{Roth,CMW,FS}. The interval recurrence is a graded
Golod--Shafarevich estimate \cite{Ershov}. Its relative-dimension
form is also related to the quantum local lemma \cite{AKS}.
We use classical symmetric group theory \cite{James,Macdonald,Sagan}
to control these constraints across several scales.

\paragraph{Guide to the proof.}
Section~\ref{sec:univ} proves the universal bound independently of
the examples. Section~\ref{sec:tools} gives both a rank test and
a way to build models from compatible forms. Section~\ref{sec:zero}
finishes the characteristic-zero case. Sections~\ref{sec:batch}
and~\ref{sec:nest} supply the modular representations and their
nested subspaces. Section~\ref{sec:product} turns these data into
identities and proves the positive-characteristic bound.

\section{One functional for all cuts}\label{sec:univ}

\subsection{A surviving degree}
Let \(U_i\) be the span of all words on \(S\) of degree at most \(i\),
with \(U_0=0\). An operation on inputs in \(U_{i_1},\ldots,U_{i_a}\)
takes its values in \(U_{i_1+\cdots+i_a}\). Lowering one index lowers
the target index by one. Thus there are induced operations on
\(G=\bigoplus_{i\ge1}G_i\), where \(G_i=U_i/U_{i-1}\).
Every identity passes to \(G\), since on homogeneous inputs all
terms have the same total degree. This \emph{length grading} preserves
dimension, excess and length. Indeed \(G_1=S\) generates \(G\), and
words of degree \(i\) on \(G_1\) span exactly \(G_i\), as in any
positive grading generated in degree one.

Every occupied degree above one is the sum of at most \(r\) smaller
occupied degrees. There are at most \(b(A,S)\) occupied degrees above
one. Consequently \(L(A,S)\le r^{b(A,S)}\). A zero-product line is
available at every budget, so the maxima exist.

Call \(d\) \emph{surviving} if some word of degree \(d\) has a nonzero
evaluation in the class. Each leaf may have a distinct name, even if
some inputs coincide. In an unbounded class, for each \(n\ge2\)
some \(d\in[n,n+r-2]\) survives. Start with a nonzero word of
degree at least \(n\). Replacing an internal vertex whose children
are leaves by one input with their product as its value decreases
the degree by at least \(1\) and at most \(r-1\). Stop just before
going below \(n\). A gap is possible. With just a ternary product
all word degrees are odd.

\subsection{Permuting a subset of the names}
Write \(\Sym_I\) for the permutations of a set \(I\), fixing its
complement, and \(\Sym_d=\Sym_{\{1,\ldots,d\}}\). We use the
standard Specht modules over \(K\). For a partition \(\lambda\) of \(d\),
a tableau \(T\) fills the boxes with the \(d\) names bijectively.
The row tabloid \(\{T\}\) remembers only the sets in each row.
In the permutation module on these tabloids put
\[
 e_T=\sum_{\gamma\in C_T}\operatorname{sgn}(\gamma)\{\gamma T\},
\]
where \(C_T\) permutes the names in each column independently.
The \(e_T\) span the Specht module \(S^\lambda\).
We use the classical fact that every simple \(K[\Sym_d]\)-module
is a quotient of some \(S^\lambda\), over the given field
\cite[Theorem~11.5]{James}. In positive characteristic this is the
classification by regular partitions for that characteristic.
We need no decomposition of an arbitrary module into simples.

\begin{lemma}[Partial orbits]\label{lem:orbit}
In any nonzero finite-dimensional \(K[\Sym_d]\)-module \(M\)
there is a nonzero \(f\) such that, simultaneously for all \(I\),
\begin{equation}\label{eq:orbit}
       \dim\Span_K(\Sym_I f)\le 2^d(\sqrt{2d})^{|I|}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a simple submodule of \(M\) and a Specht module mapping
onto it. Some \(e_T\) has nonzero image \(f\). It suffices to
bound the orbit spans of this one polytabloid.

For an integer \(k\ge0\), let \(\ell\) be the number of columns
higher than \(k\). Call these columns tall and the rest short.
Split \(I\) accordingly into \(I_t,I_s\) of sizes \(b_t,b_s\).
Write \(q_c\) for the height of column \(c\) and \(b_c\) for the
number of names of \(I\) in it. First act separately on the two sets.

Encode a tabloid by the pure tensor with one position per name,
whose entry is the basis vector indexed by that name's row.
This is an equivariant injection because the row sets determine
the tabloid. After grouping tensor positions by the columns of
the original \(T\), the tensor for \(e_T\) is a product of column
alternants. Each uses the row indices \(1,\ldots,q_c\) once.

On the tall factors, permutations within the selected positions
of each column act by sign. Thus the orbit under \(\Sym_{I_t}\)
spans a space of dimension at most
\[
             b_t! \bigg/ \prod_{c\ {\rm tall}} b_c!
                        \ \le\ \ell^{b_t}.
\]
On each short column split the alternant according to the subset
of \(b_c\) row indices assigned to its selected positions. For
each subset the tensor is, up to a shuffle sign, a product of
two alternants on the selected and the remaining positions.
There are at most \(\prod_{c\ {\rm short}}\binom{q_c}{b_c}\le2^d\)
choices in all. For each choice the complementary tensor stays
fixed under \(\Sym_{I_s}\), and the moving positions use at most
\(k\) row indices. The resulting dimension bound is \(2^d k^{b_s}\).

The subgroup acting separately has index \(\binom{|I|}{b_t}\).
Taking translates of its orbit span therefore gives the bound
\[
         2^d\binom{|I|}{b_t}\ell^{b_t} k^{b_s}
                       \le 2^d(k+\ell)^{|I|},
\]
with \(0^0=1\). All sign statements hold also in characteristic two.
Finally \(\ell=\lambda_{k+1}\), with missing parts zero.
If \(u=\min_{k\ge0}(k+\lambda_{k+1})\), the diagram contains
the staircase \((u,u-1,\ldots,1)\). Hence \(u(u+1)/2\le d\).
Choosing a minimizing \(k\) proves~\eqref{eq:orbit}.
\end{proof}

\subsection{Context ranks and the cost of a degree}
Take the free word algebra on \(x_1,\ldots,x_d\), truncated above
degree \(d\), and divide by the ideal of all substitutions into
the given identities. Denote this finite-dimensional algebra by \(Q\).
An ideal here absorbs every operation in any slot. Multilinearity
allows the substitutions and all side inputs used in generating the
ideal to be expanded into words. Thus the ideal is spanned by
multihomogeneous relations, even over a finite field. The component
\(P_d\) of multidegree \((1,\ldots,1)\) is a \(K[\Sym_d]\)-module
under relabelling.

If \(d\) survives then \(P_d\ne0\). Indeed, any degree-\(d\)
relation obtained in the truncation also holds before truncation,
since no discarded term can contribute in degree \(d\). Equivalently,
for a nonzero evaluation on \(a_1,\ldots,a_d\) in a model \(A\),
send \(x_i\) to \(a_it\) in \(\bigoplus_{j=1}^d At^j\), adding
exponents in every operation and dropping higher powers. This
algebra satisfies the identities, and the chosen value survives
times \(t^d\).

Choose \(f\in P_d^*\) by Lemma~\ref{lem:orbit} for the dual action
\((\gamma f)(z)=f(\gamma^{-1}z)\). Extend \(f\) by zero on the other
multidegrees. A context \(C[-]\) is a word with one leaf replaced
by a hole, the other leaves labelled by the generators. Include
the hole alone. Set
\[
          I_f=\{z\in Q:f(C[z])=0\text{ for every context }C[-]\}.
\]
Composing contexts and expanding side inputs into words show that
\(I_f\) is an ideal. It is graded, since a fixed context tests at
most one degree. The quotient \(A=Q/I_f\) retains degree \(d\), is
generated by the images of the \(d\) names and has length \(d\).

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
In degree \(b\) the dimension of the quotient is the rank of the
matrix \(f(C[w])\) with rows the words \(w\) of degree \(b\) and
columns the contexts with \(d-b\) ordinary leaves. This follows
by taking the kernel of the evaluation map on \(Q_b\).
Only complementary sets of distinct names contribute. Fix a row
set of names \(I\), its complement \(J\), a row tree shape and a
context shape including its hole. Once a reference filling gives
the word \(z\), this block has entries
\[
        f(\alpha\beta z)=(\alpha^{-1}f)(\beta z),
        \qquad \alpha\in\Sym_I,\quad\beta\in\Sym_J .
\]
By commutation one can exchange the roles of the two permutations.
The rows are evaluations of translates of \(f\) by \(\Sym_I\),
and the columns are evaluations of translates by \(\Sym_J\).
Taking the smaller of the two bounds from Lemma~\ref{lem:orbit}
gives block rank at most \(2^d(\sqrt{2d})^{\min(b,d-b)}\).
We need the same \(f\) for every block because the dimensions
being summed belong to one quotient.

Put \(a=|\Omega|+2\). Prefix order encodes a shape on \(h\) leaves
by fewer than \(2h\) symbols from this alphabet of operations,
ordinary leaves and a hole. There are at most \(a^{2h}\) shapes.
The number of shape pairs is at most \(a^{2d+2}\). Summing block
ranks, and counting all subsets \(I\) over all \(b\) just once,
gives
\[
 \dim A\le 4^d a^{2d+2}(\sqrt{2d})^{\lfloor d/2\rfloor}
           \le (5a^3)^d d^{d/4}\qquad(d\ge2).
\]
This proves the model bound with \(C_\Omega=5a^3\).

For \(L=\log X\), \(H=\log L\), choose a surviving degree
\(d\in[\lceil4L/H\rceil,\lceil4L/H\rceil+r-2]\).
Uniformly in this interval,
\[
 \tfrac14 d\log d+d\log C_\Omega
       = L-\frac{L\log H}{H}+O_\Omega(L/H).
\]
For sufficiently large \(X\) this is at most \(L\). The constructed
model fits the total dimension budget, and \(M_\V(X)\ge\Lambda_\V(X)\).
This proves~\eqref{eq:floor}.
\end{proof}

\section{Forcing rank by multilinear identities}\label{sec:tools}
To show sharpness we reverse the use of ranks. A matrix obtained by
permuting inputs before and after a cut factors through an actual
homogeneous component of the algebra. We will force every nonzero
such matrix at certain cuts to have large rank.

\subsection{Subspaces of matrices}
For finite-dimensional spaces \(U,V\) we identify \(U\otimes V\)
with matrices in fixed bases, using ordinary matrix rank. The rank
is unchanged on embedding the two spaces in larger ones.

\begin{lemma}[Diagonal constraints]\label{lem:code}
Let \(F=\Q\) or \(\F_p\), and \(1\le R\le\min(a,b)\).
There is a computable subspace \(W\subseteq F^{a\times b}\) with
\[
       \codim W\le (a+b-1)(R-1)m ,
       \quad m=\begin{cases}
         1& F=\Q,\\
         \max(1,\lceil\log_p(a+b-1)\rceil)& F=\F_p ,
       \end{cases}
\]
such that every nonzero member of \(K\otimes_F W\) has rank at
least \(R\) for every field extension \(K/F\).
\end{lemma}
\begin{proof}
On each antidiagonal (constant sum of indices) give its entries
distinct parameters \(z_i\) in \(F\) or, in the finite case, in
\(\F_{p^m}\). For the entries \(x_i\) impose
\(\sum_i z_i^h x_i=0\) for \(0\le h<R-1\). Expand each equation
in a ground-field basis. This gives the codimension estimate.
Any set of at most \(R-1\) columns of the resulting system on
one antidiagonal is independent over \(F\), by Vandermonde
independence before expansion. This independence persists over
every extension by a nonzero minor. We expand the
equations \emph{before} extending scalars, so \(K\) need not
contain the auxiliary finite field.

In a nonzero matrix take the first nonzero antidiagonal in order
of increasing index sum. It has at least \(R\) nonzero entries.
Choose \(R\) of them, ordering their rows increasingly and their
columns decreasingly. Entries above this new diagonal have smaller
index sum, hence vanish. The minor is nonsingular. For related diagonal
constructions see \cite{Roth,CMW,FS}.

For a deterministic choice use \(0,1,\ldots\) in row order over
\(\Q\). Over \(\F_p\) take the first monic irreducible polynomial
of degree \(m\) in lexicographic coefficient order, its power basis,
and successive distinct coefficient vectors in lexicographic order.
\end{proof}

\paragraph{A two-by-two example.}
For \(a=b=R=2\) the equations set the two main diagonal entries to
zero and require the other two entries to sum to zero. Each matrix
has the form
\(\left(\begin{smallmatrix}0&x\\-x&0\end{smallmatrix}\right)\).
Its determinant is \(x^2\), even in characteristic two.

\subsection{From matrix spaces to permutation relations}
We compose permutations by \((\rho\pi)(i)=\rho(\pi(i))\).
For finite groups \(H_1,H_2\), suppose over \(F\) that each
\(F[H_i]\) maps onto a product of full matrix algebras
\(\prod_\lambda\End(U_{i,\lambda})\). The tensor product of the
two maps is onto the product of the blocks
\(\End(U_{1,\lambda}\otimes U_{2,\mu})\).
In each block choose a subspace \(W_{\lambda\mu}\) of the indicated
tensor product, possibly zero. Let \(J\subseteq F[H_1\times H_2]\)
be the inverse image of the matrices killing these spaces:
\[
            q\in J\quad\Longleftrightarrow\quad
           q_{\lambda\mu} W_{\lambda\mu}=0\quad\text{for every block}.
\]
This is a left ideal. All the assertions about the maps and their
kernels persist over extensions by exactness of scalar extension.

\begin{lemma}[A rank test]\label{lem:test}
Suppose every nonzero vector in any of the chosen spaces has
matrix rank at least \(R\), over the field in use. If a nonzero
linear functional \(f\) on the product group algebra annihilates
\(J\), then
\[
         \rank\big(f(\alpha,\beta)\big)_{\alpha\in H_1,\ \beta\in H_2}
            \ge R .
\]
\end{lemma}
\begin{proof}
The functional descends to the product of blocks. Choose a block
on which it is nonzero. Independent row and column combinations
let us substitute arbitrary elements of the two group algebras,
in particular lifts of matrix units supported on the chosen factors.
For fixed output indices \(i,k\) the input indices give the matrix
\[
                \big(f(E_{iu}\otimes E_{kv})\big)_{u,v},
\]
where we use \(f\) also for the descended functional. This matrix
lies in \(W_{\lambda\mu}\). Indeed its pairing with every row
annihilating \(W_{\lambda\mu}\) is zero, by placing that row alone
in output position \((i,k)\). At least one such matrix is nonzero
since the matrix units span the block. Row and column combinations
cannot increase rank, proving the assertion.
\end{proof}

\subsection{Words and cuts}
For a single binary product use a seed \(z\) and a string of
steps with new inputs \(y_i\). A step labelled \(0\) replaces
the current value \(v\) by \(v y_i\), and one labelled \(1\)
replaces it by \(y_i v\). Denote the final word by
\([z;y_1,\ldots,y_t]_w\) for the binary string \(w\) of length \(t\).
Omit \(w\) when all steps are zero. These words are called combs.
For example, \([z;y_1,y_2,y_3]_{010}=(y_2(zy_1))y_3\).

A relation \(q=\sum_\pi q_\pi\pi\) on step positions prescribes
the identity
\begin{equation}\label{eq:rel}
       \sum_\pi q_\pi[z;y_{\pi(1)},\ldots,y_{\pi(t)}]_w=0.
\end{equation}
The operations stay in place. In Section~\ref{sec:product} we
always replace \(z\) by a product of two fresh variables. In
particular, all identities are multilinear. We impose a basis
of each relation space, which is equivalent to imposing it all.

Consider a nonzero evaluation in a length grading on inputs of
degree one. Use an interval of steps, keeping all earlier inputs
as the evaluated seed. Its output is nonzero, since a zero
intermediate value would kill the full evaluation. If a composite
seed is required, we use only intervals whose preceding prefix
is already a product. Split it at the root to supply the two inputs. Suppose the imposed relations on this
interval include \(J\) as above, with \(H_1\) permuting positions
before a cut and \(H_2\) positions after it. Fix all other inputs
and apply a linear functional nonzero on the unpermuted interval
output. The resulting function of \((\alpha,\beta)\) extends
linearly and kills \(J\). Its matrix factors through the
intermediate vectors at the cut. Indeed, if \(v_\alpha\in G_k\)
is the intermediate value and \(\ell_\beta\) the continuation
followed by the output functional, the entries are
\(\ell_\beta(v_\alpha)\). Thus the rank is at most \(\dim G_k\).
If \(k>1\),
Lemma~\ref{lem:test} gives
\begin{equation}\label{eq:charge}
        \dim A\ \ge\ b(A,S)\ \ge\ \dim G_k\ \ge\ R .
\end{equation}

\subsection{Realizing a compatible form}\label{sec:realize}
For the converse take a finite-dimensional \(K\)-space \(U\), a
nonzero \(t\)-linear form \(f\) on \(U\) and a string \(w\) of
\(t\ge1\) steps. For \(0\le h\le t\) let \(V_h\)
be the span of its partial evaluations on the first \(h\) arguments,
viewed as forms on the remaining arguments. In particular
\(V_0=Kf\), \(V_t=K\) and
\[
                \dim V_h\le(\dim U)^{\min(h,t-h)}.
\]
Use the external direct sum of \(U\) and the \(V_h\). A state
\(v\in V_h\), \(h<t\), and a parameter \(u\in U\) give the next
partial evaluation \(v(u,-)\in V_{h+1}\), as \(vu\) if \(w_{h+1}=0\)
and \(uv\) otherwise. All unspecified products vanish.

For a one-letter seed put \(V_0\) in degree one and use only zero
steps. For a composite seed adjoin two degree-one lines with bases
\(a,b\), with the only additional product \(ab=f\in V_0\).
Put \(V_0\) in degree two in this case. In both cases \(U\)
has degree one, and \(V_h\) has degree \(h+\deg V_0\).
Successive partial evaluations span each state space, so the
algebra is generated in degree one and has length \(t+\deg V_0\).

Consider inputs from individual summands. In the first case a
nonzero comb with at least one step, all labelled \(0\), must
start at a state. In the second case any nonzero product used
as seed is already a state. All steps after the seed must use
parameters and follow a contiguous substring of \(w\). These
requirements are unaffected by permuting the parameters.
Consequently a relation holds if \(f\) annihilates that permutation
sum on every matching interval, with arbitrary arguments elsewhere.
Indeed earlier arguments give the current partial evaluation and
later arguments test the resulting state. Multilinearity extends
this verification to all substitutions.

\Needspace{12\baselineskip}
\section{The sharp example in characteristic zero}\label{sec:zero}

\subsection{An identity list with small losses}
For \(j\ge j_0=4096\) put
\[
        s_j=2^{-3j}\sqrt{j!},\qquad
        R_j=\left\lfloor 2^{-5j}\sqrt{j!}\right\rfloor .
\]
Since \(j!\ge(j/\mathrm e)^j\), we have \(R_j\ge1\) and
\begin{equation}\label{eq:rj}
                \log R_j=\tfrac12 j\log j+O(j).
\end{equation}
Write \(H_j=\Sym_j\times\Sym_j\), acting separately on two
consecutive halves of \(j\) steps each. Use the split rational
decomposition \(\Q[\Sym_j]\simeq\prod_{\lambda\vdash j}\End(U_\lambda)\)
into ordinary Specht blocks. Indeed, the action map on rational
Specht modules becomes an isomorphism over \(\mathbb C\) by the
ordinary classification \cite[Theorem~2.4.6]{Sagan}. Its matrix
over \(\Q\) therefore already has full rank in equal dimensions,
and the same decomposition holds over every characteristic-zero
field. Write \(a_\lambda=\dim U_\lambda\).
In the block for \((\lambda,\mu)\) put \(W_{\lambda\mu}=0\) if
\(\min(a_\lambda,a_\mu)<s_j\). Otherwise take the subspace of
Lemma~\ref{lem:code} with sizes \(a_\lambda,a_\mu\) and minimum
rank \(R_j\). This specifies the left ideal \(J_j\) of
Section~\ref{sec:tools}.

Define \(\LL\) by \(x(yz)=0\) and by~\eqref{eq:rel} on \(2j\)
zero steps with seed \(z\) for a basis of each \(J_j\). Clear
denominators to obtain integers. One can construct the ordinary
matrices using polytabloids and rational elimination. The thresholds
require only integer comparisons after squaring. The list is
therefore computable, and clearing denominators preserves the
relations over any characteristic-zero field \(K\).

\begin{lemma}[Loss on a tensor interval]\label{lem:loss}
Let \(U\) have dimension \(k\) over \(K\) of characteristic zero.
Use the right action
\((y_1,\ldots,y_{2j})\cdot\pi=(y_{\pi(1)},\ldots,y_{\pi(2j)})\)
on pure tensors and extend linearly. If \(k^2\ge2j\), then
\begin{equation}\label{eq:loss}
        \dim(U^{\otimes 2j}J_j)\le 2^{2-2j} k^{2j},
        \qquad j\ge j_0 ,
\end{equation}
where the ideal is extended to \(K\).
\end{lemma}
\begin{proof}
Let \(m_\lambda\) be the multiplicity of the simple right row
module of size \(a_\lambda\) in \(U^{\otimes j}\). Its dimension
weight is \(a_\lambda m_\lambda/k^j\). On a simple row module
for a pair of blocks, the span of products by the ideal is
\(W_{\lambda\mu}^{\perp}\), the space of rows vanishing on
\(W_{\lambda\mu}\). Indeed every row of a matrix killing \(W_{\lambda\mu}\)
has this property, and any such row can be used alone.
Thus the relative loss is the average of
\(1-\dim W_{\lambda\mu}/(a_\lambda a_\mu)\) under the product
of the two weight distributions. When both dimensions are at
least \(s_j\), the loss is at most \(2R_j/s_j\le2^{1-2j}\).

The dimension of the commutant gives
\[
             \sum_\lambda m_\lambda^2=\binom{k^2+j-1}{j}.
\]
Indeed the conjugation action on \(\End(U)^{\otimes j}\) permutes
the factors, so a basis of the invariant space is given by orbit
sums indexed by multisets of \(j\) elements from \(k^2\) choices.
There are at most \(2^j\) partitions of \(j\), by comparison with
compositions. By Cauchy--Schwarz the weight of small dimensions
in one half is at most
\[
 \frac{(2^js_j^2)^{1/2}}{k^j}\binom{k^2+j-1}{j}^{1/2}
 =2^{-5j/2}\Big(\prod_{i=0}^{j-1}(1+i/k^2)\Big)^{1/2}
 \le 2^{-5j/2}\exp(j/8)\le 2^{-2j}.
\]
Counting both halves gives~\eqref{eq:loss}.
\end{proof}

\subsection{Overlapping intervals}
Fix \(t\ge1\), take \(k=\lceil\sqrt t\rceil\) and put \(U=K^k\).
For \(0\le n\le t\) let \(Y_n\subseteq (U^{\otimes t})^*\) consist
of forms annihilating the relations \(J_j\) on every interval of
length \(2j\) in the first \(n\) positions, with all other inputs
arbitrary. At \(n=t\) these conditions suffice to use a form
in Section~\ref{sec:realize}. Put \(q_n=\dim Y_n/k^t\).

To see the connection with the graded Golod--Shafarevich inequality
\cite[Theorem~2.1]{Ershov}, let \(B\) be the tensor algebra on \(U\)
modulo the homogeneous relations \(U^{\otimes 2j}J_j\) for
\(j_0\le j\le t/2\). The defining ideal in degree \(n\) is the sum
of all placements of those relations in \(n\) positions. Hence
\(Y_n\cong(B_n\otimes U^{\otimes(t-n)})^*\) and
\(q_n=\dim B_n/k^n\). We give the coefficient estimate directly
to make explicit how overlapping intervals enter.

\Needspace{6\baselineskip}
\begin{lemma}[Survival under overlapping constraints]\label{lem:rec}
We have \(q_n\ge(7/8)q_{n-1}\) for \(1\le n\le t\).
\end{lemma}
\begin{proof}
For each \(j\) with \(j_0\le j\le n/2\), exactly one new interval
of length \(2j\) ends at \(n\). Its constraint has relative
codimension at most \(2^{2-2j}\) in \(Y_{n-2j}\). Indeed all
constraints defining that space are on the preceding tensor
factors, so the last \(2j\) positions of the prefix are free there,
and Lemma~\ref{lem:loss} applies. Restricting the constraint map
to the smaller \(Y_{n-1}\) can only reduce its absolute rank.
Summing the losses gives
\[
       q_n\ge q_{n-1}-\sum_{j_0\le j\le n/2}2^{2-2j}q_{n-2j}.
\]
Put \(c=7/8\). Inductively \(q_{n-2j}\le c^{-(2j-1)}q_{n-1}\).
Since
\[
     \sum_{j\ge4}2^{2-2j}c^{-(2j-1)}
      =4c\,\frac{(4c^2)^{-4}}{1-(4c^2)^{-1}}<1-c,
\]
the induction starts at \(q_0=1\) and proves the claim.
\end{proof}

\subsection{The matching cost at every length}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(i)}]
For \(d=t+1\ge2\), take a nonzero form in \(Y_t\) and use the
one-letter seed construction of Section~\ref{sec:realize}.
All products land in positive-index state spaces, so \(x(yz)=0\).
The interval conditions verify every other defining identity.
The model has length \(d\), generating dimension \(k+1\), and
\[
           \dim A\le k+(t+1)k^{\lfloor t/2\rfloor}.
\]
Its logarithmic cost is at most \(\tfrac14d\log d+O(d)\).
A zero-product line realizes \(d=1\).

Conversely, pass any pair of length \(d\) to its length grading.
A nonzero word of degree \(d\) on generators must be a left comb
by \(x(yz)=0\). Take \(j=\lfloor(d-1)/2\rfloor\). For \(j\ge j_0\)
apply the test on the first \(2j\) steps. The prefix survives even
when one step remains at the end. Equations~\eqref{eq:charge}
and~\eqref{eq:rj} give
\[
        \log b(A,S)\ge\log\dim G_{j+1}\ge\log R_j
                    \ge\tfrac14d\log d-O(d).
\]
This proves the inverse estimate for total dimension, and the
same estimate for least excess as \(d\to\infty\).

For clarity, if every large length \(d\) costs a budget \(X\)
with \(\log X\ge(\eta-o(1))d\log d\), \(\eta>0\), then
\begin{equation}\label{eq:invert}
            d\le(\eta^{-1}+o(1))\psi(X).
\end{equation}
Indeed, given \(a>\eta^{-1}\), fix \(1/a<\eta'<\eta\). For all
large \(d\) the cost satisfies \(\log X\ge\eta' d\log d\). If
\(d\ge a\psi(X)\), monotonicity gives a lower bound of
\(\eta'a\psi(X)\log(a\psi(X))\sim\eta'a\log X\), a contradiction
for large \(X\). Use \(\eta=1/4\) and Theorem~\ref{thm:lower}.
\end{proof}

\begin{corollary}\label{cor:gen}
In \(\LL\) the least generating dimension at exact length \(d\)
is of order \(\sqrt d\).
\end{corollary}
\begin{proof}
The construction gives the upper bound. If the generating dimension
is \(k'\), then \(G_{j+1}\) is spanned by at most \((k')^{j+1}\)
left combs on a basis. Compare with \(R_j\) and take logarithms
using~\eqref{eq:rj}. Explicitly,
\(\log k'\ge\log R_j/(j+1)\ge\tfrac12\log d-O(1)\).
\end{proof}

\section{Large representations that can be nested}\label{sec:batch}

Fix a prime \(p\) and write \(F=\F_p\). In positive characteristic
the full group algebra need not split into matrix blocks. We will
use one explicit matrix quotient at each of a sequence of sizes.
To combine tests we also need many copies of a tensor product of
smaller modules inside a larger module.

\subsection{A family of partitions}
For \(m\ge1\) set
\[
 \lambda(m)=((p-1)m,(p-1)(m-1),\ldots,p-1),\qquad
 b(m)=(p-1)m(m+1)/2 .
\]
A box with arm length \((p-1)q+s\), \(0\le s<p-1\), has leg
length \(q\). Its hook length \(pq+s+1\) is prime to \(p\).
Thus these diagrams are \(p\)-cores.

\begin{lemma}\label{lem:block}
For \(\lambda=\lambda(m)\) of size \(b\), there is an explicit
\(F[\Sym_b]\)-module \(V_\lambda\) on which the action of the group
algebra is onto \(\End_F(V_\lambda)\). Its dimension \(a_\lambda\)
is the ordinary dimension \(b!/\prod_{x\in\lambda}h(x)\), where
\(h(x)\) denotes hook length. In particular
\begin{equation}\label{eq:hook}
 \tfrac12 b\log b-O_p(b)\le\log a_\lambda\le\tfrac12\log(b!).
\end{equation}
\end{lemma}
\begin{proof}
Let \(R=\Z_{(p)}\), the rational numbers with denominators prime
to \(p\). In the row-reading tableau \(T\) of shape \(\lambda\)
let \(r_T\) be the row sum and \(s_T\) the signed column sum.
Set \(c=s_T r_T\) and \(H_\lambda=\prod_{x\in\lambda}h(x)\).

Over \(\Q\) the map \(g r_T\mapsto\{gT\}\) identifies the left
ideal generated by \(r_T\) with the tabloid module, taking \(c\)
to \(e_T\). Thus right multiplication by \(c\) on \(\Q[\Sym_b]\)
has image the ordinary Specht module of dimension
\(a_\lambda=b!/H_\lambda\) by the hook-length formula
\cite[Theorem~3.10.2]{Sagan}. On this image the map is scalar
by absolute irreducibility, and it induces zero on the quotient.
Its trace is \(b!\) since the identity coefficient of \(c\) is one.
The scalar is therefore \(H_\lambda\), so \(c^2=H_\lambda c\).

Since \(p\nmid H_\lambda\), the element \(e=c/H_\lambda\)
is an idempotent in \(A_R=R[\Sym_b]\). The images of \(x\mapsto xe\)
and \(x\mapsto exe\) are free direct summands with ranks \(a_\lambda\)
and one, computed over \(\Q\). The coefficient of the identity
in \(e\) is \(1/H_\lambda\), a unit, since the row and column
groups meet trivially. Reduction to \(A=F[\Sym_b]\) therefore gives
\(\dim Ae=a_\lambda\) and \(eAe=Fe\). Put \(V_\lambda=Ae\).

For later use, multiplication gives a perfect pairing
\(eA\times Ae\to Fe\). Indeed the identity coefficient \(\tau\)
satisfies \(\tau(xy)=\tau(yx)\) and gives a nondegenerate pairing
on the group algebra by inversion of group elements. For
\(0\ne x=xe\), choose \(z\) with \(\tau(zx)\ne0\), so
\(\tau(ezx)=\tau(zxe)\ne0\). The other side follows in the same
way. Since \(\tau(e)\ne0\), every functional \(g\) on \(Ae\)
is represented by a \(y\in eA\) with \(yx=g(x)e\).
For \(x_0\in Ae\), multiplication by \(x_0y\) realizes the
rank-one map \(x\mapsto g(x)x_0\). These maps span the full
endomorphism algebra.

The largest hook is at most \(pm=O_p(\sqrt b)\). The lower
bound in~\eqref{eq:hook} follows from the factorial estimate.
The upper bound follows from the sum of squared ordinary
irreducible dimensions.
\end{proof}

\subsection{Restriction to many disjoint groups}
Number the boxes of a partition by row and column, starting at
one. Its antidiagonals have constant sum of these two indices.

\begin{lemma}[Restriction multiplicity]\label{lem:batch}
Let \(\lambda,\mu\) be two partitions of the above family, of
sizes \(n,b\), and let \(a=a_\mu\). Write \(l_1,\ldots,l_h\) for
the antidiagonal sizes of \(\lambda\) in increasing order of index
sum. Suppose
\[
                   k\le\sum_{i=1}^h\lfloor l_i/b\rfloor .
\]
For any \(k\) disjoint groups of \(b\) positions each, the restriction
of \(V_\lambda\) to the product \(\Sym_b^k\) contains a submodule
isomorphic to \(V_\mu^{\otimes k}\otimes F^L\), with the group
acting trivially on the last factor, where
\begin{align}
 L &\ge a^k\,\frac{\prod_{i=1}^h l_i!}{(b!)^k},\label{eq:mult}\\
 \log L &\ge\tfrac12 n\log n-k\log(b!)+k\log a-O_p(n).
 \label{eq:multlog}
\end{align}
\end{lemma}
\begin{proof}
First work over \(\Q\). Choose integers \(0\le k_i\le\lfloor l_i/b\rfloor\)
with \(\sum k_i=k\). Add the boxes of \(\lambda\) to the empty
diagram one antidiagonal at a time. Within antidiagonal \(i\),
add \(k_i\) successive unordered batches of \(b\) boxes, then the
remaining boxes one at a time. All boxes of that antidiagonal
are addable when it begins, as their predecessors are already
present. Thus there are \(l_i!/(b!)^{k_i}\) distinct chains of
intermediate shapes at these boundaries.

In each batch the skew diagram has no shared rows or columns.
Its skew Schur function is \(s_{(1)}^b\), since the boxes can
be filled independently. The coefficient of \(s_\mu\) is \(a\)
by the ordinary branching rule. A singleton contributes one.
Iterating the Littlewood--Richardson restriction rule
\cite[Chapter I, Sections 5 and 9]{Macdonald} now gives
\eqref{eq:mult} for the ordinary multiplicity. The singleton
factors are trivial and the prescribed position groups are
obtained by conjugation.

To transfer this bound, use the idempotent \(e_\mu\) of
Lemma~\ref{lem:block} for each group, and put \(f=e_\mu^{\otimes k}\).
It acts idempotently on the free \(R\)-module
\(R[\Sym_n]e_\lambda\). Its image is a direct summand, so its
dimension upon reduction equals its rational rank. Over \(\Q\)
the idempotent \(e_\mu\) has rank one on the simple module of
shape \(\mu\) and vanishes on the others, by the ordinary matrix
decomposition. Thus \(\dim_F fV_\lambda\) is precisely the ordinary
multiplicity just estimated.

Write \(D=F[\Sym_b^k]\). By tensoring the perfect pairings of
Lemma~\ref{lem:block} we get \(fDf=Ff\) and a perfect pairing
\(fD\times Df\to Ff\). For \(Y=V_\lambda\) the map
\[
              Df\otimes_F fY\longrightarrow Y,\qquad x\otimes y\mapsto xy
\]
is injective. In a relation \(\sum_i x_i y_i=0\) with \(x_i\)
a basis of \(Df\), multiply on the left by its dual basis in
\(fD\) to obtain each \(y_i=0\). Since \(Df\simeq V_\mu^{\otimes k}\)
as a left module, this proves the claimed inclusion without any
modular branching assumption.

Finally \(h\le pm_\lambda'=O_p(\sqrt n)\), where
\(\lambda=\lambda(m_\lambda')\). Convexity gives
\[
       \sum_i\log(l_i!)\ge n\log(n/h)-O(n)
                     \ge\tfrac12 n\log n-O_p(n).
\]
Substitution in~\eqref{eq:mult} proves~\eqref{eq:multlog}.
\end{proof}

\section{Rank conditions at every dyadic scale}\label{sec:nest}

The representation sizes will have to grow fast enough to fit
all child groups into the next module. To avoid gaps between
these sizes we test \emph{all} intermediate powers of two.
Only the representation sizes require a new restriction argument.

\subsection{Choosing nested sets of positions}
Let \(P_1\) be the least power of two with \(\sqrt{P_1}\ge32p\).
For \(e\ge1\) set
\[
 Q_e=4^{e-1}P_1,\qquad P_{e+1}=Q_eP_e^2,\qquad
 k_e=P_{e+1}/P_e=Q_eP_e.
\]
These are powers of two. Inductively \(Q_e\le P_e\), since
\(Q_{e+1}=4Q_e\le P_{e+1}\). In particular \(k_e\le P_e^2\).
Moreover \(\log P_e\ge2^{e-1}\log P_1\), so
\begin{equation}\label{eq:scales}
 \log P_{e+1}=2\log P_e+\log Q_e=(2+o(1))\log P_e .
\end{equation}
The factor \(Q_e\) provides room for rounding the numbers of
batches in Lemma~\ref{lem:batch}.

At level \(e\), choose \(b_e\) to be the largest size \(b(m)\)
not exceeding \((1-2^{-e})P_e\). Use the corresponding module
\(V_e\) of Lemma~\ref{lem:block}, of dimension \(a_e\).
We check that the larger module can accommodate a copy of the
smaller one for \emph{every} child interval.

\begin{lemma}\label{lem:fit}
One has \(b_e/P_e\ge1/3\) and \(b_e/P_e\to1\).
Lemma~\ref{lem:batch} applies with
\(n=b_{e+1}\), \(b=b_e\), \(k=k_e\).
\end{lemma}
\begin{proof}
Consecutive sizes differ by \((p-1)(m+1)\). Since
\(b(m)\le P\) implies \(m\le\sqrt{2P/(p-1)}\), the shortfall
from the prescribed size is at most \(3p\sqrt P\). Hence
\[
     1-2^{-e}-3p/\sqrt{P_e}\le b_e/P_e\le 1-2^{-e}.
\]
This proves the first assertion. To estimate the gain in density,
use \(\sqrt{P_{e+1}}=P_e\sqrt{Q_e}\) and
\(2^{-e-1}\sqrt{Q_e}=\sqrt{P_1}/4\ge8p\). Then
\[
 \frac{b_{e+1}}{P_{e+1}}-\frac{b_e}{P_e}
   \ge 2^{-e-1}-\frac{3p}{\sqrt{P_{e+1}}}
   =\frac{\sqrt{P_1}/4-3p/P_e}{\sqrt{Q_e}}
   \ge\frac{2p}{\sqrt{Q_e}} .
\]
There are at most \(h\le2p\sqrt{P_{e+1}}\) antidiagonals in
the parent diagram. Thus \(h b_e/P_{e+1}\le2p/\sqrt{Q_e}\).
It follows that \(b_{e+1}-k_e b_e\ge h b_e\), so
\(\sum_i\lfloor l_i/b_e\rfloor\ge b_{e+1}/b_e-h\ge k_e\).
\end{proof}

Partition the positive integers into intervals of length \(P_e\)
starting at \(1\) modulo \(P_e\). Call these the level-\(e\)
intervals. Select \(b_e\) positions in each, using the same pattern
at that level. At level one select the first \(b_1\).
In a parent interval of length \(P_{e+1}\), retain all the selections
of its \(k_e\) children and complete to \(b_{e+1}\) by taking the
first available positions. This is possible by Lemma~\ref{lem:fit}.
All the selections inside a parent now belong to its selected set.
Identify the selected positions with the letters of the corresponding
symmetric group in increasing order.

\subsection{Tests inside one parent}
We recursively choose nonzero subspaces \(W_e\subseteq V_e\);
write \(w_e=\dim W_e\) and start with \(W_1=V_1\).
For each dyadic length \(D\) (a power of two) with
\[
          P_e<D\le P_{e+1},\qquad D=2vP_e,\qquad j=D/2 ,
\]
consider every interval of length \(D\) starting at \(1\) modulo
\(D\) inside the parent. Both halves consist of \(v\) complete
children. Each half has a product of \(v\) symmetric groups acting
independently on their selected sets. Its group algebra maps onto
\(\End(V_e^{\otimes v})\), by tensoring the surjections in
Lemma~\ref{lem:block}.

Set
\begin{equation}\label{eq:target}
       N_D=w_e^v,\qquad R_D=\max\{1,\lfloor 2^{-4j} N_D\rfloor\}.
\end{equation}
Apply Lemma~\ref{lem:code} to two copies of \(W_e^{\otimes v}\)
to obtain a space \(C_D\) of \(N_D\)-by-\(N_D\) matrices with
minimum nonzero rank at least \(R_D\) over every extension.
View it inside \(V_e^{\otimes v}\otimes V_e^{\otimes v}\).
Define \(J_D\) in the algebra of the two half groups by the condition
that its elements kill \(C_D\), as in Lemma~\ref{lem:test}.
The permutation action fixes all unselected positions. Use the
same bases and space \(C_D\) on all translates of this pattern.

Define \(W_{e+1}\) in \(V_{e+1}\) as the intersection of the kernels
of the following operators on the selected parent positions:
\begin{itemize}[leftmargin=1.5em]
\item in each child, all elements of \(F[\Sym_{b_e}]\) that
annihilate \(W_e\) in \(V_e\),
\item on each indicated dyadic interval, the elements of \(J_D\).
\end{itemize}
Here kernels may be computed using bases of the indicated spaces.
In particular, any relation acting inside a child and killing
\(W_e\) automatically kills \(W_{e+1}\). This implication iterates
over all ancestors.

\begin{lemma}[Dimension retained after restriction]\label{lem:retained}
All the spaces \(W_e\) are nonzero, with
\begin{equation}\label{eq:retained}
       \tfrac12 b_e\log b_e-O_p(e b_e)
          \le\log w_e\le\tfrac12\log(b_e!).
\end{equation}
In particular \(\log w_e\sim\tfrac12 P_e\log P_e\).
\end{lemma}
\begin{proof}
Suppose \(w_e>0\). By Lemmas~\ref{lem:batch} and~\ref{lem:fit},
\(V_{e+1}\) contains \(V_e^{\otimes k_e}\otimes F^{L_e}\)
as a module for the child groups. On the subspace
\(E\otimes F^{L_e}\), \(E=W_e^{\otimes k_e}\), all the first
set of operators vanish.

For each dyadic interval impose \(C_D\) on its \(2v\) factors
of \(E\), leaving all other factors free. This suffices to kill
\(J_D\). The relative codimension is zero for \(R_D=1\).
Otherwise it is at most \(2mR_D/N_D\), with
\(m=\max(1,\lceil\log_p(2N_D-1)\rceil)\).
As \(\log N_D\le v\log a_e\le j\log j\), it is bounded by
\[
        2(2+j\log j)\,2^{-4j}\le2^{-2j}\qquad(j\ge16).
\]
There are exactly \(k_e-1\) dyadic intervals under consideration:
there are \(k_e/2\) at the first size, \(k_e/4\) at the next,
and so on down to one. Each has \(j\ge P_e\).
The sum of all relative codimensions is at most
\(P_e^2 2^{-2P_e}<1/2\), even though the tests overlap.
Tensoring the intersection with the entire multiplicity space yields
\begin{equation}\label{eq:recpositive}
            \log w_{e+1}\ge \log L_e+k_e\log w_e-1 .
\end{equation}
This also proves nonvanishing.

For \(n=b_{e+1},\, b=b_e\), the right side is at least
\[
   \tfrac12 n\log n-O_p(n)
      +k_e\big(\log a_e+\log w_e-\log(b!)\big)
\]
by~\eqref{eq:multlog}. If \(\log w_e\ge\tfrac12 b\log b-c_e b\),
then~\eqref{eq:hook} and \(k_e b\le n\) show that we may take
\(c_{e+1}=c_e+C_p\) for a fixed constant \(C_p\).
The base case and the upper bound follow from Lemma~\ref{lem:block}.
Finally \(e=o(\log P_e)\) and \(b_e/P_e\to1\), giving the asserted asymptotic formula.
\end{proof}

The multiplicity \(L_e\) is essential to this argument. The term
\(\log L_e\) in~\eqref{eq:recpositive} accounts for the increase
from the child scale \(\log b_e\) to the parent scale
\(\log b_{e+1}\).

\section{One product in positive characteristic}\label{sec:product}

\subsection{Reading the alignment from a comb}
Let \(\nu_2(i)\) be the exponent of two in the positive integer
\(i\), and let \(\omega_i=\nu_2(i)\bmod 2\). This is the classical
period-doubling sequence \cite{Spitalsky}, since
\(\omega_{2i-1}=0\) and \(\omega_{2i}=1-\omega_i\). It begins
\[
                        0100010101000100 .
\]
A factor is a contiguous finite substring. We use the symbols to
specify whether to multiply each new input on the right or left.
To recognize the beginning of a test we reserve one symbol just
before its active positions.

\begin{lemma}[Recognizing a marked interval]\label{lem:recognize}
For a power of two \(D\), call a length-\((D+1)\) factor
\emph{marked} if it occurs at a positive multiple of \(D\).
Every occurrence of a marked factor starts at a multiple of \(D\).
There are exactly three marked factors for each \(D\).
All factors of any prescribed length can be listed effectively.
\end{lemma}
\begin{proof}
Suppose a marked factor occurs at \(s=mD\) and also at \(s+h>0\)
with \(D\nmid h\). Write \(k=\nu_2(|h|)<\log D\).
Both \(s\) and \(s+2^{k+1}\) lie in \([s,s+D]\). They are
consecutive multiples of \(2^{k+1}\), so one of them, say \(i\),
has valuation exactly \(k+1\). But \(i+h\) has valuation \(k\).
The symbols at this pair of positions disagree.

For \(0<i<D\) we have \(\omega_{mD+i}=\omega_i\), so only the
endpoints vary. At least one of \(m,m+1\) is odd. Thus at least
one endpoint equals \((\log D)\bmod 2\), and the three possible
endpoint pairs all occur for \(m=1,2,3\).

To list length-\(t\) factors, take a dyadic \(P>t\). For each
starting residue modulo \(P\), every symbol away from a multiple
of \(P\) is determined. At most one multiple of \(P\) occurs,
and both parities there are attained by translation by multiples
of \(P\). This gives exactly the required factors.
\end{proof}

For example, at \(D=4\) the marked words are \(00101\), \(10100\)
and \(00100\). The unmarked word \(01010\) occurs at positions
five and seven. This shows why the lemma restricts its claim
about starting positions to marked factors.

\Needspace{12\baselineskip}
\subsection{The defining list}
Define \(\HH_p\) using one product by the following rules.
\begin{enumerate}[leftmargin=2em,label=\textup{(\arabic*)}]
\item Impose \((xy)(zu)=0\).
\item For each binary string \(w\) of length \(t\) that is not
a factor of \(\omega\), impose \([xy;y_1,\ldots,y_t]_w=0\).
\item For each dyadic \(D>P_1\) use each of the three marked words
of length \(D+1\). Impose~\eqref{eq:rel} with seed \(xy\), fixing
the first step and letting \(J_D\) act on steps \(2,\ldots,D+1\).
\end{enumerate}
The first two rules implement the left and right multiplication
encoding of \cite{MV}. The third adds the nested rank tests.
At every occurrence starting at \(s\), the active interval
\([s+1,s+D]\) starts at \(1\) modulo \(D\). For the unique
\(e\) with \(P_e<D\le P_{e+1}\), this interval lies in a single
level-\((e+1)\) parent because \(D\) divides \(P_{e+1}\). The
fixed step at \(s\) may lie in the previous parent. Its position
does not affect the groups on the \(D\) active steps.

For a degree cutoff \(n\) only \(D+3\le n\) can contribute to
rule (3). Each required \(W_e\) depends only on earlier levels.
Use lexicographic order and reduced row echelon form to choose
bases in the finite group algebra calculations. With the factor
enumeration this computes the defining list through any given
degree, uniformly from \(p\). The list works over every extension
of \(F\).

The composite seed \(xy\) matters here. At the first product of
two leaves, interchanging the names would also interchange what
is to be regarded as the initial leaf. Starting the binary string
after this product makes every subsequent orientation unambiguous.

\subsection{Compatibility of the identities}
\begin{lemma}\label{lem:positivewitness}
The class \(\HH_p\) has a model of each positive length over \(F\).
\end{lemma}
\begin{proof}
Take the prefix of \(\omega\) of length \(t=P_E\). The
level-\(E\) selection in this prefix contains all the smaller
selections. Let \(H\) be the symmetric group on these \(b_E\)
positions, fixing all other positions. Take \(v\in W_E\) and a
functional \(\ell\) on \(V_E\) with \(\ell(v)\ne0\).
Let \(U\) have basis \(u_1,\ldots,u_t\). Define a \(t\)-linear form
on basis tuples by
\[
        f(u_{\rho(1)},\ldots,u_{\rho(t)})=\ell(\rho v)
              \quad(\rho\in H),
\]
and set it to zero on every other tuple. This includes tuples with
repetitions. The form is nonzero at the identity permutation.

Every occurrence in this prefix of a word in (3) uses an aligned
interval of \(D\) active positions. The level-\((e+1)\) parent
of this interval lies in the prefix, since \(D\le P_E\) and all
periods are nested. Each permutation in the relation thus belongs
to \(H\). By the definition of \(W_{e+1}\) and inheritance up to
\(W_E\), every relation \(q\) kills \(v\). Acting on a basis tuple
indexed by \(\rho\in H\), the permutation sum evaluates to
\(\ell(\rho qv)=0\) with our convention for composition. A tuple
outside this orbit cannot be moved into it by an element of \(H\).
This verifies the interval conditions on arbitrary inputs.

Apply the composite-seed construction of Section~\ref{sec:realize}.
Products of two states vanish, and every product lies in the
direct sum of the state spaces, giving (1). A nonzero evaluation after the initial product
follows a substring of the prefix, which proves (2). The interval
conditions give (3). The resulting length is \(P_E+2\).
Each lower degree is nonzero by following a nonzero evaluation
to the top. The sum of components above any given degree is an
ideal, so truncation realizes every smaller positive length.
Extension of scalars preserves these examples by multilinearity.
\end{proof}

\Needspace{24\baselineskip}
\subsection{A cut in every sufficiently long word}
\begin{proof}[Proof of Theorem~\ref{thm:sharp}\textup{(ii)}]
By the preceding lemma the class is unbounded. Consider any pair
of large length \(d\) over any extension field of \(F\). In its
length grading take a nonzero word of degree \(d\) on degree-one
inputs. By (1) no internal vertex has two internal children, so
the word is a comb starting with a product of two leaves.
By (2) the \(t=d-2\) remaining steps form a factor of \(\omega\).

Choose the largest dyadic \(D\le t/2\). Then \(D>t/4\), and
\(D>P_1\) once \(t\ge4P_1\). In any occurrence of the factor
move forward \(\delta\) steps to the first position divisible by
\(D\), allowing \(\delta=0\). Since
\[
             0\le\delta\le D-1,\qquad \delta+D+1\le2D\le t ,
\]
there is room for the fixed step and the entire active interval.
The seed before the fixed step is already a product. The cut in
rule (3) is after \(j=D/2\) active steps and thus lies in degree
\(2+\delta+1+j\). Equation~\eqref{eq:charge} gives
\(b(A,S)\ge R_D\) over the given field.

Write \(D=2vP_e\) with \(P_e<D\le P_{e+1}\).
Here \(e\to\infty\) with \(d\). Lemma~\ref{lem:retained}
and~\eqref{eq:target} yield
\[
 \log N_D=\frac{D}{2P_e}\log w_e
       =\big(\tfrac14+o(1)\big)D\log P_e,\qquad
 \log R_D\ge\log N_D-2D-1 .
\]
The relative error in the first estimate depends only on the
level. The second estimate uses \(\max(1,\lfloor x\rfloor)\ge x/2\)
for \(x>0\). By~\eqref{eq:scales},
\[
 \log t-2<\log D\le\log P_{e+1}=(2+o(1))\log P_e .
\]
Combining these inequalities, using \(t=d-2\), gives
\[
 \log b(A,S)\ \ge\ \log R_D\ \ge\
                \big(\tfrac1{32}-o(1)\big)d\log d .
\]
Now apply~\eqref{eq:invert} and Theorem~\ref{thm:lower}.
\end{proof}

The factor \(1/32\) in logarithmic cost comes from \(1/4\) at the
matrix cut, a guaranteed fraction \(1/4\) of the steps, and
a factor \(1/2\) in comparing the logarithms of the successive
interval lengths \(P_e\) and \(P_{e+1}\). The last two losses explain why this
argument leaves the optimal coefficient at a fixed prime open.

\Needspace{38\baselineskip}
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.
\medskip
\pdfbookmark[1]{References}{bibliography}

\end{document}